\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Which planar first-passage shapes occur? A characterization by boundary normals},
  pdfauthor={Yutong Zhang and Yaoran Yang},
  pdfsubject={First-passage percolation, computable analysis and realizability}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Linf}[1]{\lVert #1\rVert_\infty}
\newcommand{\one}[1]{\lVert #1\rVert_1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cost}{\mathcal M}
\newcommand{\tab}{\mathcal A}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\citeurl}[2]{\href{#1}{#2}}
\allowdisplaybreaks[2]
\begin{document}

\title[Planar first-passage shapes and boundary normals]{Which planar first-passage shapes occur?\\
A characterization by boundary normals}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 21, 2026}

\begin{abstract}
Given a program that approximates a convex body, can we decide whether the body occurs as a limit shape in planar first-passage percolation? We study independent, identically distributed edge times on the square lattice with subcritical mass at zero and a finite second moment for the minimum of four independent times. We characterize realizability by a countable family of sharp inequalities on boundary normals. Their constants are uniformly computable. The inequalities determine the least normalized moment of a realizing law, and the minimum is attained whenever finite.

Every nonconstant admissible law gives a regular $C^1$ boundary. The only realizable polygons are coordinate diamonds. We construct computable strictly convex $C^1$ bodies outside the range arbitrarily close to the disk. Realizability is undecidable even for programs promised to approximate a normalized gauge and its first derivative. For each fixed integer bound of at least four on the normalized moment, the recognition problem is $\Pi^0_1$-complete under promise-preserving many-one reductions.
\end{abstract}

\maketitle

\section{The classification problem}
Assign i.i.d.\ edge weights $t_e$ with Borel law $\nu$ on $[0,\infty)$ to the undirected nearest-neighbor graph on $\Z^2$. For vertices $x,y$, let $T(x,y)$ be the infimum of the costs of finite paths between them. A path pays for every traversal. Write
\[
 Y=\min(t_1,t_2,t_3,t_4),\qquad M(\nu)=\E_\nu Y^2,
\]
where the four times are independent. We call $\nu$ admissible if
\begin{equation}\label{eq:admit}
 \nu(\{0\})<1/2,\qquad M(\nu)<\infty .
\end{equation}
For $v\in\Z^2$ the time constant $\mu_\nu(v)$ is the almost sure limit of $T(0,nv)/n$. Under \eqref{eq:admit} it extends to a norm on $\R^2$. Its unit ball $B_\nu$ is the deterministic limit shape. We call a compact convex set $B$ \emph{realizable} if $B=B_\nu$ for some admissible $\nu$. This is the planar case of \cite[\S2.5.1, (2.12)]{ADH}.

The forward problem takes a law and a moment bound as input and asks for approximations to $\mu_\nu$. The inverse problem takes a description of $B$ and asks whether any admissible law realizes it. We give a computable procedure for the forward problem and prove that the inverse decision problem is undecidable even when the input program supplies approximations to a normalized $C^1$ gauge and its derivative.

\smallskip\noindent\textbf{Prior work.}
OpenAI Codex \cite{Davis} gave a countable necessary and sufficient test in terms of support values $\max_{x\in B}u\cdot x$. Our test uses the directions of the supporting lines and recovers the least normalized moment. We extend the strip argument of \cite{R413} to nonconstant admissible laws with no further restriction on the atom at the minimum. This rules out the axis-aligned square in dimension two, as asked in \cite[Question 5]{ADH}.

\smallskip\noindent\textbf{The normal profile.}
Let $B$ be a compact convex set with $0$ in its interior, invariant under coordinate permutations and independent changes of sign. Call these the lattice symmetries. Its gauge $g_B(x)=\inf\{s>0:x\in sB\}$ is a norm. Put $h_B(t)=g_B(1,t)$. For $0<t<1$ define the normal profile using the right derivative $h_{B,+}^\prime$ by
\begin{equation}\label{eq:profile}
 w_B(t)=\frac{h'_{B,+}(t)}{h_B(t)}.
\end{equation}
Let $N_B(t)$ be the set of nonzero outward normals at $(1,t)/h_B(t)$. For $u\in N_B(t)$ we have $u_1+tu_2>0$ since zero is interior. With $B^\circ=\{y:y\cdot x\le1\text{ for all }x\in B\}$,
\[
 h_B(t)=\max_{y\in B^\circ}(y_1+ty_2),\qquad
 w_B(t)=\max_{u\in N_B(t)}\frac{u_2}{u_1+tu_2}.
\]
Indeed the right derivative is the largest $y_2$ among the maximizers. For $\varepsilon>0$, let $y$ and $y^\varepsilon$ maximize at $t$ and $t+\varepsilon$, respectively. Comparing the two affine functions gives
\[
 y_2\le\frac{h_B(t+\varepsilon)-h_B(t)}{\varepsilon}
       \le y^\varepsilon_2.
\]
Compactness gives a limit point of $y^\varepsilon$ as $\varepsilon\downarrow0$, and every such limit maximizes at $t$. The maximizers at $t$ are exactly the normals scaled to satisfy $y_1+ty_2=h_B(t)$. Finally $h_B$ is even and convex, $h_B(t)\ge h_B(0)$, and its slopes are bounded in magnitude by $g_B(0,1)=h_B(0)$. Thus $0\le w_B(t)\le1$.

For the coordinate vectors $e_1,e_2$, define the least normalized moment
\begin{equation}\label{eq:cost}
 \cost(B)=\inf_{\nu:\,B_\nu=B}\frac{M(\nu)}{\mu_\nu(e_1)^2},
 \qquad \inf\varnothing=+\infty ,
\end{equation}
where only admissible laws enter. Scaling all times by $\lambda>0$ multiplies the norm by $\lambda$ and the moment by $\lambda^2$.

\begin{theorem}\label{th:main}
A compact convex set lacking the lattice symmetries or an interior neighborhood of zero is unrealizable. For every other compact convex set $B$ the following assertions hold.
\begin{enumerate}
\item Every realizable $B$ is either a coordinate diamond $\{x:\one{x}\le b\}$ with $b>0$ or has a regular $C^1$ boundary. Exactly the constant admissible laws give diamonds.
\item There is a uniformly computable table of real numbers $\tab(F,z,k)$ indexed by nonempty finite lists $F$ of rationals in $(0,1)$, vectors $z\in[0,1]^{|F|}\cap\Q^{|F|}$ and positive integers $k$. For $F=(t_1,\ldots,t_l)$ write $w_B(F)=(w_B(t_i))_{i=1}^l$. Then
\begin{equation}\label{eq:dual}
 \cost(B)=\sup_{F,z,k}
  \bigl(\tab(F,z,k)-k\Linf{w_B(F)-z}\bigr).
\end{equation}
In particular, $B$ occurs if and only if the numbers on the right are bounded above. Whenever finite, the infimum in \eqref{eq:cost} is a minimum.
\end{enumerate}
\end{theorem}
On input $(F,z,k,j)$ the algorithm in Section~\ref{sec:table} returns a rational within $2^{-j}$ of $\tab(F,z,k)$. Each constant is sharp. Testing realizability requires a common bound over all triples $(F,z,k)$. Section~\ref{sec:logic} shows why this distinction matters for decision algorithms.

\smallskip\noindent\textbf{From paths to algorithms.}
For $a=\inf\supp\nu$, the norm satisfies $\mu_\nu(v)\ge a\one{v}$. At strict inequality, a local change of edge weights gives shortcuts along any sufficiently fast crossing outside a rare event. At equality, a comparison with directed paths controls the supporting lines. The resulting differentiability lets us approximate each normal by two secants. This step is needed to compute the table from finite data.

\section{Two estimates for paths}\label{sec:blocks}
Write $\mu=\mu_\nu$. By the time-constant and shape theorems \cite[Theorems 2.1--2.2, 2.5--2.6, 2.16 and (2.4)]{ADH}, for $M(\nu)<\infty$ and $v\in\Z^2$,
\[
 \frac{T(0,nv)}n\longrightarrow\mu(v)
 \quad\text{almost surely and in }L^1,\qquad
 \mu(v)=\inf_{n\ge1}\frac{\E T(0,nv)}n .
\]
When $\nu(\{0\})$ is at least the bond threshold $1/2$, $\mu(e_1)=0$. Symmetry and subadditivity give $\mu(v)\le\one{v}\mu(e_1)=0$. We need this case in Section~\ref{sec:table}. Under \eqref{eq:admit}, the shape theorem gives the stronger uniform estimate
\begin{equation}\label{eq:shape}
 T(0,x)=\mu(x)+o(\Linf{x})\quad\text{almost surely as }\Linf{x}\to\infty .
\end{equation}

\begin{lemma}\label{lem:net}
For an admissible law and fixed $0<C<\infty$, as $L\to\infty$,
\[
 \frac1L\max_{x,y\in[-CL,CL]^2\cap\Z^2}
       |T(x,y)-\mu(y-x)|\longrightarrow0
 \quad\text{in probability}.
\]
\end{lemma}
\begin{proof}
Let $D(x,y)=|T(x,y)-\mu(y-x)|$. For fixed $\gamma>0$ cover the box by $O_C((1+\gamma^{-1})^2)$ sup-norm balls of radius $\gamma L+2$ centered at lattice points in the box. For each center $w$, translation invariance and \eqref{eq:shape} give $\max_y D(w,y)/L\to0$ in probability. Indeed, for the translated box, displacements of bounded size contribute $o(1)$ after division by $L$, and \eqref{eq:shape} controls all larger displacements uniformly. A union bound suffices for the finitely many centers.

For $w$ within $\gamma L+2$ of $x$, the triangle inequalities give
\[
 D(x,y)\le D(w,y)+D(w,x)+2\mu(x-w).
\]
Divide by $L$, take the maximum over $x,y$, and let $L$ tend to infinity. The last term contributes at most $2\gamma\max_{\Linf{z}=1}\mu(z)+o(1)$. Let $\gamma\downarrow0$.
\end{proof}

For a positive integer $L$, tile the lattice by $C_i=Li+\{0,\ldots,L-1\}^2$, $i\in\Z^2$, and put $C_i^+=C_i+([-L,L]^2\cap\Z^2)$. Break a simple path into pieces by stopping each time its displacement from the most recent starting vertex first has sup norm $L$. Retain the final remainder of displacement less than $L$. A full piece starting in $C_i$ lies in $C_i^+$, and there are at most nine choices for the next tile.

\begin{lemma}\label{lem:rare}
In each enlarged tile consider the event that a path from a site of $C_i$ to a site at displacement of sup norm $L$ has cost at most a prescribed function of its displacement, staying in $C_i^+$. Let its probability be $q$, the same in all tiles. A full piece is bad if it witnesses this event. For $m\ge1$ and a fixed initial tile, the probability that some simple path has $m$ full pieces of which at least $\delta m$ are bad is at most
\[
                         (18 q^\delta)^m \qquad (0<\delta<1).
\]
\end{lemma}
\begin{proof}
Fix the tile itinerary and designate $\lceil\delta m\rceil$ bad indices. The selected witnesses use disjoint edges even if their tiles coincide. Their joint disjoint occurrence has probability at most $q^{\lceil\delta m\rceil}$ by the van den Berg--Kesten inequality \cite{BK}. There are at most $9^m$ itineraries and $2^m$ index sets.

To include atoms and non-strict cost bounds, generate the times from independent uniform variables by the nondecreasing quantile map, setting its value at zero to zero. Round the uniforms down to $b$ binary places. The rounded times increase to the original times almost surely because a uniform variable avoids the countably many discontinuities. Loop erasure reduces each test to finitely many simple paths. Hence the rounded events decrease to the original events, including at equality.

At every precision the edges of disjoint original witnesses give disjoint sets of bits certifying the rounded events. Complement the bits so that the events are increasing. The union of the certificates for the first $j$ witnesses certifies their disjoint occurrence, so induction applies the finite BK inequality even to repeated events. Let $b\to\infty$.
\end{proof}
Every path from $x$ to $y$ costs at least $T(x,y)$. For the threshold $\mu(y-x)-\eta L$ with fixed $\eta>0$, Lemma~\ref{lem:net} therefore gives $q\to0$ as $L\to\infty$.

\section{Ruling out corners above the minimum cost}\label{sec:strict}
Fix an admissible law and let $a=\inf\supp\nu$. Each path to $x$ from zero costs at least $a\one{x}$, so $\mu(x)\ge a\one{x}$. Suppose there is a corner in direction $u=(1,b)$ with $|b|\le1$ and
\begin{equation}\label{eq:strict}
                             \mu(u)>a\one{u}.
\end{equation}
Write $r(x)=x_2-bx_1$, $m_0=\mu(u)$ and let $a_-<a_+$ be the left and right derivatives of $\mu(1,t)$ at $b$. A corner means that the set of linear functionals dominated by $\mu$ and equal to $\mu$ at $u$ is not a singleton. By the polar formula of Section~1, applied on both sides of $b$, the extreme second coordinates of these functionals are $a_-$ and $a_+$. Their values at $u$ fix their first coordinates. Thus the two extreme supporting functionals and their midpoint are
\[
 f_\pm(x)=m_0x_1+a_\pm r(x),\qquad f=(f_++f_-)/2 .
\]
For a path $P$ of displacement $\Delta P$ and cost $t(P)$, define its defects $H_\pm(P)=t(P)-f_\pm(\Delta P)$. Column $i$ consists of the vertices with $x_1=i$. Put $K=100(1+|a_-|+|a_+|)$. Define
\[
 D(s,n)=\{x\in\Z^2:-n\le x_1\le2n,\ |r(x)|\le8s\}.
\]
Let $E(s,n)$ mean that a path in $D(s,n)$ from column zero to column $n$ costs strictly less than $m_0n+Ks$.

\subsection{Two crossing estimates}
The proof of \cite{R413} uses $\nu(\{a\})<1/2$ to lower individual edge times. We extract two consequences of its strip estimates that require only \eqref{eq:admit}, then replace the single-edge argument by a change of measure on squares.
\begin{proposition}\label{prop:strip}
Assume the corner hypothesis above. For dyadic $s$ put $n=s^3$. Let $F_s$ be the event that a path $P$ from column zero to column $n$ stays in
\[
 \{x\in\Z^2:-2n\le x_1\le3n,\ |r(x)|\le9s\}
\]
and has $H_+(P)<-s$. Then
\[
 \lim_{s\to\infty}\PP(F_s)=0,\qquad
 \limsup_{s\to\infty}\PP(E(s,s^3))>0 .
\]
\end{proposition}
\begin{proof}
Since $n/s=s^2\to\infty$, the first limit follows from the proof of \cite[Lemma 5]{R413} with $A=2$, $R=9$, $\varepsilon=1$ and polynomial exponent $3$. That proof uses the uniform shape estimate and bounded-edge detours under \eqref{eq:admit}.

For the second assertion suppose $\PP(E(s,s^3))\to0$. Choose $q_0>0$ with $400(2q_0)^{1/16}<1/2$ as in \cite[(8.1)]{R413}. For $j\ge j_0$ large enough, the assumed limit guarantees a first dyadic span $L_j\le2^{3j}$ at which $\PP(E(2^j,L_j))\le q_0$. Every smaller dyadic span has crossing probability greater than $q_0$. The short-crossing argument following Lemma~6 of \cite{R413} gives $L_j/2^j\to\infty$.

Since $0<2^{-4j}L_j\le2^{-j}$, there are infinitely many strict record minima starting at $j_0$. At each such $j$,
\[
 L_{j-i}\ge 2^{-4i}L_j\qquad (1\le i\le j-j_0).
\]
These are the scale bounds (5.6) and (5.7) used in the proofs of Lemmas 7 and 8 of \cite{R413}. In the notation of (6.1) there, the largest lookback is $\lceil(\log_2 L_j-1)/4\rceil\le 3j/4+1$. Hence all earlier indices needed in that argument are at least $j_0$ for large $j$.

Set $\eta=\min(1,(a_+-a_-)/8)$. Along the record scales $s=2^j$, the proof of \cite[Lemma 8]{R413} shows that the probability of a path in $|x_1|\le4L_j$, $|r|\le4s$ with either defect less than $-\eta s$ tends to zero. The transverse enlargement may depend on the auxiliary mesh index $J$. One fixes $J$ before applying the crossing estimate, takes the limit along the records, and only then lets $J\to\infty$ \cite[Finding F7]{audit}.

Fix one sufficiently large record scale. For this paragraph stop each piece at the first absolute horizontal displacement of $2L_j$ or absolute transverse displacement of at least $s$. By the disjoint-witness argument in \cite[(8.2)--(8.6)]{R413}, for all sufficiently large $N$, the probability of a simple path from zero with $N$ full pieces and $t(P)-f(\Delta P)<N\eta s/2$ is at most
\[
196^N(2q_0)^{\lfloor N/16\rfloor}.
\]
This is summable in $N$. For $z_t=(t,\lfloor bt\rfloor)$ take a simple path $P_t$ of cost at most $T(0,z_t)+1$. Since $N+1\ge t/(2L_j)$, Borel--Cantelli gives
\[
 \liminf_{t\to\infty}\frac{t(P_t)-f(z_t)}t
     \ge \frac{\eta s}{4L_j}>0
\]
almost surely. Yet \eqref{eq:shape} and $f(z_t)=m_0t+O(1)$ give a limit of zero.

The extra atom bound in \cite{R413} enters through (5.1)--(5.4) in its proof of Lemma~6, as detailed in its Section~10. The hypothesis of the contradiction supplies exactly the conclusion of that lemma.
\end{proof}

\subsection{A change of measure on squares}
Outside an event of probability $o(1)$, each simple crossing witnessing $E(s,s^3)$ has shortcuts available in many disjoint squares. We use random weight changes to turn such a crossing into a witness for $F_s$.

\begin{lemma}\label{lem:off}
There is no corner satisfying \eqref{eq:strict}.
\end{lemma}
\begin{proof}
On $\Linf{z}=1$, $\mu(z)=f(z)$ can hold only at $u$. Indeed equality requires $f_+(z)=f_-(z)$, so $r(z)=0$, and the negative ray gives a negative functional value. Compactness and \eqref{eq:strict} give $d>0$ such that for every $z$,
\begin{equation}\label{eq:two}
 \max\{\mu(z)-f(z),\,\mu(z)-a\one{z}\}\ge d\Linf{z}.
\end{equation}
Put $B_f=\max_{\Linf{z}=1}|f(z)|$. Choose $0<\eta<d/16$ and $0<\delta<1/8$ with $B_f\delta<d/16$. Fix $L$ large enough that Lemma~\ref{lem:rare}, with bad threshold $\mu(z)-\eta L$, has $18q^\delta<1/2$.

Let $n=s^3$. On $E(s,n)$ take the first simple witness $P$ in a fixed enumeration and partition it at sup displacement $L$ as in Section~\ref{sec:blocks}. It has $m\ge n/L-1$ full pieces. There are $O(s+1)$ possible initial tiles. By summing Lemma~\ref{lem:rare} over the tiles and $m$, the event of a witness with at least $\delta m$ bad pieces has probability $o(1)$.

Outside this exceptional event, a good full piece $U$ of displacement $z$ has defect $t(U)-f(z)\ge-\eta L$. If $\mu(z)-f(z)\ge dL$ its defect is at least $(d-\eta)L$. A bad piece or the remainder has defect at least $-B_f L$. The total defect is at most $(K+8|a_++a_-|)s$. Hence the number $J$ of good pieces with $\mu(z)-f(z)\ge dL$ satisfies
\[
 dLJ\le (K+8|a_++a_-|)s+\eta Lm+B_f L(\delta m+1).
\]
Since $s/m\to0$, we have $J/m\le(\eta+B_f\delta)/d+o(1)<1/8+o(1)$. Fewer than $\delta m$ pieces are bad, so at least $m/2$ good pieces satisfy $\mu(z)-a\one{z}\ge dL$ for large $s$. Each costs at least $a\one{z}+(d-\eta)L$.

A tile contains at most $L^2$ starting points on a simple path. Color the tile indices by their two residues modulo four. For at least one color, at least $m/(32L^2)$ distinct tiles admit such a piece. Select one piece per such tile. For this color the enlarged tiles are disjoint. In each selected tile the piece can be replaced by a shortest coordinate path between its endpoints in the enlarged tile.

For each color $c$ define a separate experiment. Activate the enlargement of every tile of color $c$ meeting $D(s,n)$ independently with probability $\eps=Hs/n=H/s^2$, where $H$ is fixed and $s$ is sufficiently large. The set of eligible tiles is deterministic. In an activated enlargement replace each internal edge time $t$ by $\min(t,t')$ using independent draws $t'$ from $\nu$ conditioned on $[0,a+d/8]$. This interval has probability $p>0$. No time increases. For a selected piece in an activated tile the coordinate path saves at least
\[
                   (d-\eta)L-(d/8)\one{z}\ \ge\ dL/2 .
\]
Replacements can be concatenated in path order. Repeated visits in the resulting path are allowed.

For any Borel set $B$, the event $\min(t,t')\in B$ implies $t\in B$ or $t'\in B$. Thus the new edge law is dominated by $(1+p^{-1})\nu$. On an activated square with $e_L$ internal edges the density $D$ relative to the original product law is bounded by $(1+p^{-1})^{e_L}$. Since $\E D=1$, the mixture density $1+\eps(D-1)$ has second moment $1+\eps^2\E(D-1)^2\le1+C_L\eps^2$. There are $O_L(ns)$ disjoint squares for color $c$. Their independence gives the output law $Q_c$ the bound
\begin{equation}\label{eq:l2}
        \E_{\PP}\bigl[(dQ_c/d\PP)^2\bigr]\le
        \exp(C'_L H^2s^3/n)=\exp(C'_LH^2).
\end{equation}

Let $A_c$ consist of the configurations in $E(s,n)$ outside the exceptional event whose first qualifying color is $c$. Break all selection ties deterministically. On $A_c$ at least $\kappa n$ distinct tiles are selected, with $\kappa=1/(64L^3)$ for large $s$. Conditional on the original weights, the probability of fewer than $\kappa Hs/2$ activations among these tiles is at most $e^{-\kappa Hs/8}$ by the binomial tail bound. Choose $H$ so that
\[
                     \kappa H dL/4>K+16|a_+|+1 .
\]
On the complementary activation event the saving is at least $\kappa HdLs/4$. Since $|r(\Delta P)|\le16s$, the new path has $H_+<-s$. Every shortcut stays within $O(L)$ of the original strip and hence lies in the region defining $F_s$ for large $s$. All supports and thresholds in $F_s$ refer to the original law. By \eqref{eq:l2} and Cauchy--Schwarz,
\[
 (1-e^{-\kappa Hs/8})\,\PP(A_c)
 \le Q_c(F_s)
 \le e^{C'_LH^2/2}\PP(F_s)^{1/2}=o(1).
\]
Summing over the sixteen colors and restoring the exceptional event gives $\PP(E(s,s^3))\to0$, contradicting Proposition~\ref{prop:strip}.
\end{proof}

\section{Contact with the minimum-time diamond}\label{sec:contact}
It remains to handle $\mu(v)=a\one{v}$ for some nonzero $v$. Here $a>0$ by nondegeneracy. After rescaling and reflecting, assume $a=1$, $v=(\xi,1-\xi)$, $0\le\xi\le1$, and $\mu(v)=1$. Put $p=\nu(\{1\})$. The case $p=1$ gives the coordinate diamond. We prove uniqueness of the supporting functional when $p<1$.

Auffinger and Damron \cite{AD} proved differentiability at the edge of the percolation cone. See also \cite[Theorems 2.24--2.25 and Remark 2.26]{ADH}. We adapt their bypass construction to derive uniqueness at contact directly from \eqref{eq:admit}, which permits $\E t_e=\infty$.

\subsection{A half-line inequality}
Use the level $x_1+x_2$ as height and $x_1$ as horizontal coordinate. In independent Bernoulli bond percolation of density $r\in(0,1)$ allow only north and east steps. Let $R_h$ be the rightmost horizontal coordinate reachable at level $h$ from the whole half-line of coordinates $j\le0$ at level zero. For fixed $h$, $R_h\le h$ and its negative tail is exponentially bounded. Indeed the length-$h$ straight east paths from the successive starting points are edge-disjoint, each open with probability $r^h$.

\begin{lemma}\label{lem:half}
For every $p<r<1$ and positive integer $h$,
\[
                         \E_r R_h\ \ge\ h\max(\xi,1-\xi).
\]
\end{lemma}
\begin{proof}
Choose $\gamma>0$ with $\nu([1,1+\gamma])\le r$. Put $u=\nu([1,1+\gamma])$. Declare all edges with times in this interval open. For each remaining edge independently declare it open with probability $(r-u)/(1-u)$. The open indicators are i.i.d.\ Bernoulli variables of parameter $r$. For $N=mh$, take a path from zero to $(\lfloor \xi N\rfloor,N-\lfloor \xi N\rfloor)$ with cost at most the infimum plus one. Its cost is $N+o(N)$ almost surely by \eqref{eq:shape}.

Stop at the first visits to levels $h,2h,\ldots,mh$. Each part costs at least $h$. Call a part a failure if it is not a directed open path. A backward step forces at least $h+2$ steps, while a closed edge adds at least $\gamma$ to the cost above the length. Thus each failure contributes at least $\min(2,\gamma)$ to the excess cost. There are $o(m)$ failures for fixed $h$. Their total length, including the tail after the last stop, is at most $h$ times the number of failures plus the total excess $o(m)$.

Fix a list of failure indices and a nonnegative integer length for each. Starting with $U_0=0$, compute an upper bound $U_i$ on the horizontal coordinate at stop $i$. At a listed failure, add its length to $U_{i-1}$. Otherwise let $U_i$ be the rightmost coordinate reachable by a directed open path across slab $i$ from the half-line ending at $U_{i-1}$. Induction gives the bound for every path consistent with the list.

For each fixed list, the tested increments are independent copies of $R_h$. The current half-line endpoint depends only on previously tested slabs, and horizontal translation along a level preserves the law. The recursion reads no edge at a listed failure, even if the failed path leaves its slab. We use this unconditional distribution for each list before taking a union bound.

Fix $\lambda>0$. For any number $j\le m$ of tested parts, the probability that the sum of the $j$ increments exceeds $j\E_r R_h+\lambda m$ is at most $e^{-c_\lambda m}$ with $c_\lambda>0$. Indeed $R_h$ is integrable and bounded above, so for small $t>0$ its centered log moment generating function is at most $\lambda t/2$. Exponential Markov gives $c_\lambda=\lambda t/2$, uniformly in $j\le m$. The number of prescriptions with at most $\delta m$ failures and total failed length at most $\delta m$ is at most
\[
           \sum_{l=0}^{\lfloor\delta m\rfloor}
             \binom ml\binom{\lfloor\delta m\rfloor+l}{l}.
\]
For $0<\delta<1/2$ this is at most
$(m+1)\exp(m[\delta\log(e/\delta)+2\delta\log2])$,
by $\binom ml\le(em/l)^l$ for $l>0$ and the bound $2^{2\delta m}$ for the second factor. Choose $\delta$ so the exponent per step is below $c_\lambda$. The union bound and Borel--Cantelli now apply simultaneously to all lists of the prescribed size. Eventually the selected path has such a list. With $j=m-o(m)$ tested parts, its endpoint satisfies
\[
 \lfloor\xi mh\rfloor
 \le \sum_{i=1}^j R_h^{(i)}+o(m)
 \le j\E_r R_h+\lambda m+o(m),
\]
where $R_h^{(i)}$ are the increments for that list. Divide by $m$ and let $\lambda\downarrow0$. Interchanging the axes gives the other bound.
\end{proof}

In particular $p>0$. Otherwise the lemma would hold for arbitrarily small $r$, while $R_1\le1$ and $\PP_r(R_1=1)=r$ give $\E_r R_1\le r$.

\subsection{Gaining distance with a two-step detour}
Suppose that some supporting functional $f\le\mu$ with $f(v)=1$ differs from $x_1+x_2$. After interchanging the axes if necessary its coefficient difference is $c=f(1,-1)>0$. In particular
\begin{equation}\label{eq:fc}
                f(x)=x_1+x_2+c\bigl(x_1-\xi(x_1+x_2)\bigr).
\end{equation}
Fix an integer $A\ge2$ with $A>2/c$. Choose $D>1$ with $\nu([1,D])>p$. For $p<r<\nu([1,D])$ use a second coupling. Let $B_e$ be independent Bernoulli variables of parameter $(r-p)/\nu((1,D])$, independent of the weights. Define
\[
 \omega_e=\ind_{\{t_e=1\}}+\ind_{\{1<t_e\le D\}} B_e,\qquad
 \mathcal F=\sigma(\omega_e:e\text{ an edge}).
\]
The indicators $\omega_e$ are i.i.d.\ with mean $r$. All path choices below use only $\mathcal F$. On $\{\omega_e=1\}$ the conditional probability of $t_e>1$ is $(r-p)/r$, and $t_e\le D$. Therefore $\E[t_e\mid\mathcal F]$ on this event is at most
\[
                           b_r=1+(D-1)(r-p)/r .
\]

Initialize with $\{(-j,j):j\ge0\}$. At each block of $A$ levels start with the reachable set on its bottom diagonal and let $z$ be its rightmost site, with abscissa $x$. Always retain the ordinary directed descendants at the top. The bypass event consists of the following two conditions, adapted from \cite[Definition 3.1 and Lemma 3]{AD}.
\begin{enumerate}
\item The three edges along $z,\ z+(1,0),\ z+(1,-1),\ z+(2,-1)$ are open, as are all edges of the directed cone of depth $A-1$ from the last vertex.
\item The north edge from $z$, both outgoing directed edges from $z+(1,0)$, and both outgoing directed edges from $z+(-j,j)$ for $1\le j\le A-2$ are closed.
\end{enumerate}
These are compatible requirements within the slab, with probability $\rho_A(r)>0$ continuous for $0<r<1$. When they hold add the top sites with abscissae $x+2,\ldots,x+A+1$. They are accessible by an undirected open path of length $A+2$. An ordinary path from $z$ stops by step two. All other starts that can reach the top have abscissa at most $x-A+1$, so their descendants have abscissa at most $x+1$. At every finite stage the reachable set is almost surely infinite by the straight-path trials from the original half-line. The number $K_n$ of successful bypass events in $n$ blocks has mean $n\rho_A(r)$ by conditioning on the past.

Let $X_n$ be the rightmost resulting vertex at height $An$. Its abscissa satisfies
\begin{equation}\label{eq:bypass}
                      \E X_{n,1}\ \ge\ \E_r R_{An}+An\rho_A(r).
\end{equation}
Couple the processes allowing bypasses in the first $j$ and first $j-1$ blocks using the same indicators. Their inputs to block $j$ coincide. Condition on all indicators through that block. If the bypass event fails, their future reachable sets coincide. Otherwise write $S$ for the ordinary top set and $I$ for the added interval. Let $R(U)$ be the rightmost final coordinate reachable from $U$ in the remaining ordinary slabs, with $R(\varnothing)=-\infty$ and the same convention if no site is reachable.

For each fixed future, the gain $(R(I)-R(S))_+$ can only decrease if $S$ is enlarged to the half-line ending at $x+1$. Adjoining $I$ to this half-line shifts its endpoint to $x+A+1$. Independence of the future and translation invariance give an expected gain of exactly $A$ for the half-lines. The maxima for the two coupled processes are integrable since they lie between the ordinary maximum and $(A+2)n$. Thus each block increases the expected final coordinate by at least $A\rho_A(r)$. Summing over $j=1,\ldots,n$ proves \eqref{eq:bypass}.

Lemma~\ref{lem:half} and \eqref{eq:fc} give $\E f(X_n)\ge An(1+c\rho_A(r))$. The construction gives an open path from the initial half-line to $X_n$ of length at most $An+2K_n$. Take the first such path $P_n$ in a fixed enumeration. It is $\mathcal F$-measurable. Counting repeated traversals,
\[
 \E[t(P_n)\mid\mathcal F]\le b_r(An+2K_n).
\]
Its start $u=(-j,j)$ satisfies $f(u)=-cj\le0$. Fix $C>A/c$. If $X_{n,1}\ge-Cn$, then $j\le(A+2+C)n$, so both endpoints lie in $[-(2A+2+C)n,(2A+2+C)n]^2$. Lemma~\ref{lem:net} gives
\[
 f(X_n)\le f(X_n-u)\le\mu(X_n-u)\le T(u,X_n)+o_{\PP}(n).
\]
Otherwise \eqref{eq:fc} gives $f(X_n)\le0$. In both cases $(f(X_n)-t(P_n))_+/n$ tends to zero in probability. It is bounded by $A+c(A+2)$ since $X_{n,1}\le(A+2)n$. Its expectation thus tends to zero. Using $\E K_n=n\rho_A(r)$ yields
\[
                 \E f(X_n)\le b_r(An+2n\rho_A(r))+o(n).
\]
Combining the bounds, dividing by $An$ and taking $n\to\infty$ gives
\[
  1+c\rho_A(r)\le b_r(1+2\rho_A(r)/A).
\]
Now $r\downarrow p$ gives $c\rho_A(p)\le2\rho_A(p)/A$ since $b_r\to1$. This contradicts $A>2/c$ and $\rho_A(p)>0$. The contact direction has a unique supporting functional.

\begin{corollary}\label{cor:reg}
Under \eqref{eq:admit} every nonconstant law has a time norm differentiable off the origin and a regular $C^1$ unit sphere.
\end{corollary}
\begin{proof}
Signed permutations, Lemma~\ref{lem:off} and the contact argument cover all directions. At each nonzero point the subdifferential of $\mu$ consists of its supporting functionals. A singleton subdifferential gives differentiability, and the gradients vary continuously because every limit point in the compact dual unit ball supports $\mu$ at the limiting point. With $e(\theta)=(\cos\theta,\sin\theta)$ the position $e(\theta)/\mu(e(\theta))$ and its derivative have determinant $\mu(e(\theta))^{-2}>0$. A positive constant time gives $\mu=a\one{\cdot}$, which proves the polygon assertion of Theorem~\ref{th:main}.
\end{proof}

\section{Computing the constants}\label{sec:table}
We represent a real $x$ by an oracle that on input $j$ returns a rational within $2^{-j}$ of $x$. Such an oracle is called a \emph{name} for $x$. A real is computable if it has a computable name. A uniform algorithm also takes the finite problem parameters as inputs.

Map a time $t$ to $u=t/(1+t)$ and measure distance between the resulting laws on $[0,1]$ by $W_1$, the infimum of $\E|U-V|$ over couplings. A name for a law returns on request $j$ a finite list of rational locations and rational masses giving a probability measure within $2^{-j}$ in this metric. The distance between two such lists is rational and computable by integrating the absolute difference of their cumulative distribution functions.

\subsection{An effectively compact domain}
For an integer $C\ge1$ write $\mathcal K_C=\{\nu:M(\nu)\le C\}$. Allow temporarily the point $u=1$ corresponding to $t=+\infty$. As integers $R\to\infty$, the expectations of $(Y\wedge R)^2$ increase to $M$ and are computable continuous functions with explicit Lipschitz bounds. Indeed $t\wedge R$ has Lipschitz constant $(1+R)^2$ as a function of $u$. Coupling four samples independently gives the bound $8R(1+R)^2$ for these expectations. Thus $M$ is lower semicontinuous and $M>q$ is semidecidable for rational $q$. A search over truncations and precisions halts as soon as a lower estimate exceeds $q$. Finite $M$ excludes any mass at infinity. Since probability measures on a compact interval form a compact space in $W_1$, $\mathcal K_C$ is compact.

To construct a finite net within $\mathcal K_C$, first consider rounding an arbitrary member down on the $u$ grid $i/N$, $0\le i<N$, capping the last interval at $(N-1)/N$. Round each cumulative probability up to a multiple of $1/N$. This preserves their order and changes the integral of the distribution function by at most $1/N$. By the one-dimensional formula for $W_1$, total error is at most $2/N$. Both steps decrease times in stochastic order. Enumerate all grid laws with such masses whose moment is at most $C$, a rational test. They form a finite $2/N$-net in $\mathcal K_C$.

We use \emph{effective compactness} in the following form. Given an enumeration of rational open balls, we can semidecide whether they cover $\mathcal K_C$. Search over $N$ and finite prefixes of the enumeration. For every net point $x$ require a listed ball of center $y$ and radius $r$ with $W_1(x,y)+2/N<r$. This certifies coverage. Conversely, a cover has a finite subcover. The maximum of $r-W_1(x,y)$ over that subcover has a positive minimum on $\mathcal K_C$, so the search terminates.

An effectively open set is an enumerated union of such balls relative to the domain. For a computable function with a known Lipschitz bound, strict comparisons with rationals give effectively open sets by evaluating at net points with an allowance for the radius and the evaluation error. Finite intersections can be enumerated by listing smaller balls inside all the given balls. To test coverage of an effectively closed subset, add its effectively open complement to the proposed cover.

\subsection{Uniform evaluation of the time norm}
\begin{lemma}\label{lem:computation}
On $\mathcal K_C$, $\mu_\nu(v)$ is uniformly computable from $C$, a name for $\nu$ and a rational vector $v$, including the case $\mu_\nu=0$.
\end{lemma}
\begin{proof}
By homogeneity it suffices to treat nonzero lattice vectors $v$. We enumerate all strict rational upper and lower bounds on $\mu_\nu(v)$ by tests that are open in the input law.

\smallskip\noindent\textit{Upper bounds.}
Join adjacent vertices by four edge-disjoint paths of lengths $1$, $3$, $3$ and $9$. For the edge from $(0,0)$ to $(1,0)$ the last route goes via $(-1,0),(-1,2),(2,2),(2,0)$ along straight segments. The other two detours go around the adjacent faces. For their minimum cost $D_0$, independence between paths and the union bound give
\[
 \PP(D_0>s)\le81\,\PP(t>s/9)^4,\qquad \E D_0^2\le6561 C .
\]
The second estimate follows by integrating the first against $2s\,\mathrm ds$ and using $\PP(t>u)^4=\PP(Y>u)$. In a box including these translated and rotated paths along a fixed shortest route to $x$, the restricted time $T_{\rm box}(0,x)$ has second moment at most $6561 C\one{x}^2$ by Minkowski's inequality. Since $(x_0-R)_+\le x_0^2/R$ for $x_0\ge0$, its mean is at most
\[
           \E\bigl[T_{\rm box}(0,x)\wedge R\bigr]+6561 C\one{x}^2/R.
\]
First clip every edge at $R$, compute the shortest path, and then take the minimum of the result and $R$. This yields exactly $T_{\rm box}(0,x)\wedge R$. Changing the clipped edge weights changes this quantity by at most the sum of their absolute changes, since a shortest path may be simple. Independent couplings therefore give a Lipschitz constant $e(1+R)^2$ for the expectation on a box with $e$ edges. For a rational atomic law we compute it by enumerating all edge assignments.

Set $x=nv$ and divide the bound by $n$. For fixed $n$ and box the error vanishes as $R\to\infty$. On increasing boxes the restricted times decrease to $T(0,x)$ and are dominated by the integrable time in the first box. The infimum formula in Section~\ref{sec:blocks} now shows that a parallel search over $n$, boxes, cutoffs and precisions enumerates all strict rational upper bounds.

\smallskip\noindent\textit{Lower bounds.}
Zero is always a lower bound. Take a rational linear functional $\ell$ and $c>0$ rational. Put $B_\ell=\max_{\Linf{x}=1}|\ell(x)|$. Choose rational $\delta\in(0,1)$ with $\delta(c+B_\ell)<c$. For a tile of side $L$ let $q$ be the probability in Lemma~\ref{lem:rare} with threshold $\ell(z)+cL$. Accept the certificate if
\begin{equation}\label{eq:cert}
                              18q^\delta<1/2 .
\end{equation}
The event defining $q$ uses a weak inequality. To semidecide the strict test \eqref{eq:cert}, clip the times at an integer $R>(B_\ell+c)L$. Let $D$ be the minimum of clipped cost minus threshold over the indicated simple paths. Then the event is exactly $D\le0$, since a path using a clipped edge cannot meet the threshold. The continuous functions $(1-j\max(D,0))_+$ decrease to its indicator. Their expectations $q_j$ have computable Lipschitz bounds $je(1+R)^2$, where $e$ is the number of edges. Search in parallel for a $j$ and a rational upper estimate $u$ of $q_j$ with $18u^\delta<1/2$. This succeeds exactly when \eqref{eq:cert} holds, since $q_j\downarrow q$.

By Lemma~\ref{lem:rare} and Borel--Cantelli, almost surely all simple paths from zero with sufficiently many pieces have fewer than $\delta m$ bad pieces. Their cost minus $\ell$ of the displacement is bounded below by
\[
                   mL\bigl(c-\delta(c+B_\ell)\bigr)-B_\ell L .
\]
A path to $nv$ has at least $n\Linf{v}/L-1$ full pieces. Erasing loops, taking the infimum over paths and then using directional convergence from Section~\ref{sec:blocks} proves $\mu_\nu(v)\ge\ell(v)$.

If $\mu_\nu(v)>0$, shrink a supporting functional at $v$ slightly and approximate it by a rational one. Nondegeneracy permits a rational $c>0$ with $\ell(x)+2c\Linf{x}\le\mu_\nu(x)$ for every $x$, while $\ell(v)$ is arbitrarily close to $\mu_\nu(v)$. Lemma~\ref{lem:net} gives \eqref{eq:cert} for large $L$. If $\mu_\nu=0$ the initial lower bound zero suffices. Dovetail the lower tests over $\ell,c,\delta,L$ and the upper tests above. Once the gap is less than $2^{-j}$, return the midpoint for request $j$.
\end{proof}

Write $\mathcal S_C=\{\nu\in\mathcal K_C:\mu_\nu(e_1)=1\}$. By Lemma~\ref{lem:computation}, the two strict tests $\mu_\nu(e_1)<1$ and $\mu_\nu(e_1)>1$ enumerate its complement in $\mathcal K_C$. Hence $\mathcal S_C$ is effectively compact. All its members are admissible by the zero-time threshold. Their normal data $w_{B_\nu}(t)$ are uniformly computable for rational $0<t<1$. In fact the secants
\[
 \frac{\mu_\nu(1,t)-\mu_\nu(1,t-h)}{h}
 \ \le\ h'_{B_\nu}(t)\ \le\
 \frac{\mu_\nu(1,t+h)-\mu_\nu(1,t)}{h}
\]
converge to the same value as rational $h\downarrow0$ with $0<t-h<t+h<1$. This follows from Corollary~\ref{cor:reg} and, for the constant law, from linearity on this interval. Take dyadic $h\downarrow0$ and evaluate each norm value to error at most $h^2$. Each secant then has error at most $2h$. Use these enlarged brackets and an interval for $\mu_\nu(1,t)$ to enclose the ratio in \eqref{eq:profile}. On $\mathcal S_C$ the denominator is at least one. For any admissible law with a supplied moment bound, refine until its lower endpoint is positive. In either case the interval width tends to zero, so the algorithm terminates at any requested precision.

The same brackets give continuity on $\mathcal S_C$. At a fixed law, first choose $h$ so the exact secants differ by less than the desired slack. With this $h$ fixed, both secants and the denominator vary continuously with the law. This bounds the profile at all nearby laws.

\subsection{Computing the sharp constants}
For the finite indices of Theorem~\ref{th:main}, set $C=k+2$ and compute
\begin{equation}\label{eq:tab}
 \tab(F,z,k)=\min_{\nu\in\mathcal S_C}
         \left(M(\nu)+k\Linf{w_{B_\nu}(F)-z}\right).
\end{equation}
The minimum exists by lower semicontinuity and compactness. The constant law $\delta_1$ gives an objective at most $1+k$. Every normalized law with $M>k+2$ has larger objective. Thus the minimum is unchanged if we allow every admissible law with $\mu_\nu(e_1)=1$.

For a lower approximation enumerate rationals $q$ for which
\[
             M(\nu)+k\Linf{w_{B_\nu}(F)-z}>q
                    \quad\text{on all of }\mathcal S_C .
\]
Enumerate rational balls where a truncated moment exceeds a rational $m$ and secant bounds enclose the normal coordinates in a rational box $I$. Use finite intersections of the strict tests above, restricting the normal bounds to $\mathcal S_C$. Keep a ball if $m+k\inf_{y\in I}\Linf{z-y}>q$. The infimum is the maximum of the coordinate distances to the corresponding intervals. Convergence of the truncations and secants places every point satisfying the strict inequality in $\mathcal S_C$ in a retained ball. Add the balls certifying $\mu_\nu(e_1)\ne1$ and test coverage of $\mathcal K_C$. Running these searches in parallel over $q$ enumerates all strict lower bounds.

For an upper approximation enumerate all finitely supported rational laws $\lambda$ with rational times and $\lambda(\{0\})<1/2$. Keep decreasing upper estimates for the infimum of the computable values
\begin{equation}\label{eq:upper}
          \frac{M(\lambda)}{\mu_\lambda(e_1)^2}
                  +k\Linf{w_{B_\lambda}(F)-z}.
\end{equation}
By scaling and the cutoff observation every such value is an upper bound. For a minimizer of \eqref{eq:tab}, use its rounded laws from the nets above. They converge weakly, their moments converge by lower semicontinuity and stochastic domination, and their axial time constants tend to one by Lemma~\ref{lem:computation}. Eventually their axial constants are positive, which implies admissibility. Scaling leaves the profile unchanged. At each listed $t$, first fix a secant step and pass to the limit in the function values, then let the step tend to zero. Differentiability of the limiting profile $h_{B_\nu}$ at $t$ gives convergence of the normal data. Hence the infimum in \eqref{eq:upper} equals \eqref{eq:tab}. Run both searches until the interval is narrow enough. This proves uniform computability even though $M$ need not be continuous in the chosen metric.

\subsection{Sufficiency and attainment}
Let $V$ denote the right side of \eqref{eq:dual}. If $\nu$ realizes $B$, divide its times by $\mu_\nu(e_1)$ in \eqref{eq:tab}. Thus $V\le\cost(B)$. Conversely assume $V<\infty$. Enumerate the rationals in $(0,1)$, take the first $j$ as $F_j$, and choose $z_j\in[0,1]^j\cap\Q^j$ at sup distance at most $j^{-2}$ from $w_B(F_j)$. Here we only need existence of $z_j$. A minimizer $\nu_j$ of \eqref{eq:tab} for $(F_j,z_j,j)$ satisfies
\begin{equation}\label{eq:witness}
 M(\nu_j)+j\Linf{w_{B_{\nu_j}}(F_j)-z_j}\le V+1/j .
\end{equation}
All $\nu_j$ belong to a common compact $\mathcal S_C$ for an integer $C>V+1$. For each of the first $j$ directions the error in the normal data is at most $V/j+2/j^2$ by \eqref{eq:witness}. Lower semicontinuity of $M$ and continuity of each such coordinate along a convergent subsequence give $\nu_*$ with $M(\nu_*)\le V$ and $w_{B_{\nu_*}}(t)=w_B(t)$ at every rational $t$ in the open octant.

The right derivative $h'_{B,+}$ is right continuous on $(0,1)$ by convexity. Thus the profiles agree there. The functions $\log h_B$ and $\log h_{B_{\nu_*}}$ are Lipschitz on $[0,1]$ and have equal derivatives almost everywhere. By absolute continuity they differ by a constant. Symmetry and homogeneity give $g_B=g_B(e_1)\mu_{\nu_*}$ everywhere. Multiplying the times by $g_B(e_1)$ realizes $B$ at cost at most $V$. This proves equality and attainment and finishes Theorem~\ref{th:main}.

For each individual inequality the constant is sharp. Substitute the body of a minimizer in \eqref{eq:tab}. Its least moment cannot be smaller than that of this minimizer, since that would lower the objective with the profile unchanged.

For a version using only rational comparisons, suppose a name provides $u_{i,j}$ with $|u_{i,j}-w_B(t_i)|\le2^{-j}$. Compute a rational $a_j$ with $0\le\tab(F,z,k)-a_j\le2^{-j}$. Then \eqref{eq:dual} gives
\[
 B\text{ is realizable}\quad\Longleftrightarrow\quad
 \exists m\in\N\ \forall F,z,k,j\quad
 a_j\le m+k\max_i|u_{i,j}-z_i|+k2^{-j}.
\]
The forward implication uses the triangle inequality. For the reverse implication let $j\to\infty$ for each triple, keeping $m$ fixed. This test uses a name for the normal data. The recognition results below take programs for the gauge as input and do not require computing one-sided derivatives of an arbitrary convex body.

\section{The complexity of recognizing realizable shapes}\label{sec:logic}
Normalize $g(e_1)=1$ and restrict to norms with the lattice symmetries. Identify each norm $g$ with its profile $h(t)=g(1,t)$ on $[0,1]$. This determines the full norm by symmetry and homogeneity. For $C\ge1$ an integer, let $\mathcal G_C$ consist of the profiles obtained from $\mathcal S_C$. By attainment, $h\in\mathcal G_C$ exactly when the unit ball of $g$ has $\cost\le C$. Unrestricted realizability is membership in $\bigcup_{C\ge1}\mathcal G_C$.

A name for $h$ returns on input $j$ a rational piecewise linear function $p_j$ with $\Linf{p_j-h}\le2^{-j}$. For a $C^1$ name the underlying norm must be $C^1$ off zero, and a second output approximates $h'$ with the same guarantee. We use the distance
\[
 d_{C^1}(h,\tilde h)=
 \max\{\Linf{h-\tilde h},\Linf{h'-\tilde h'}\}.
\]
The decision algorithm receives a program index. The promise is that the program halts on every precision request and supplies a valid name. A profile is computable if it has a computable name.

\begin{lemma}\label{lem:closed}
For a given normalized continuous profile $h$, one can enumerate all rational $d>0$ for which its uniform distance to $\mathcal G_C$ exceeds $d$.
\end{lemma}
\begin{proof}
Each profile from $\mathcal S_C$ is $1$-Lipschitz, by $g(e_2)=1$. Lemma~\ref{lem:computation} and finite meshes thus compute it in the uniform metric. Cover $\mathcal S_C$ by the strict tests $|h(t)-\mu_\nu(1,t)|>d$ at rational $t\in[0,1]$. For each fixed law, a sup error greater than $d$ is witnessed at a rational point by continuity. The minimum sup error over $\mathcal S_C$ is attained by compactness. Thus coverage is equivalent to the strict distance bound. Section~\ref{sec:table} gives the required search.
\end{proof}

\begin{theorem}\label{th:dense}
From any normalized computable $C^1$ input and any positive rational tolerance, one can uniformly construct a normalized computable $C^1$ norm within that tolerance whose unit ball is strictly convex and unrealizable.
\end{theorem}
\begin{proof}
Let $g$ be the input norm and $\tau>0$ the requested tolerance. Set $b_0=\min(1/2,\tau/4)$ and $g_0=(1-b_0)g+b_0\|\cdot\|_2$. The initial change in $d_{C^1}$ is at most $b_0$ since normalized profiles lie in $[1,2]$ and their derivatives in $[0,1]$. At stage $j\ge1$ set $\lambda_j=b_{j-1}/16$ and form
\[
             q_j=(1-\lambda_j)g_{j-1}+\lambda_j\Linf{\cdot}.
\]
The derivative of $t\mapsto q_j(1,t)$ jumps by $\lambda_j$ at $1$ since $\max(1,|t|)$ has a unit jump in slope there. The function is differentiable at zero, which excludes the coordinate diamond. Theorem~\ref{th:main} therefore rules out $q_j$. Its profile has positive distance to the compact set $\mathcal G_j$. Take the first positive rational $d_j$ certified by Lemma~\ref{lem:closed} as a strict lower bound on that distance.

Replace $\Linf{\cdot}$ in $q_j$ by $\|\cdot\|_{2l}$. Search for an integer $l\ge1$ with $\lambda_j(2^{1/(2l)}-1)<d_j/4$. This bounds the change in the uniform profile norm, so the new norm $g_j$ has profile distance greater than $3d_j/4$ from $\mathcal G_j$. Its $C^1$ distance to $g_{j-1}$ is at most $2\lambda_j$ by the same bounds used at initialization. The new summand has profile $(1+t^{2l})^{1/(2l)}$ with computable derivative on $[0,1]$. For example, the derivative is Lipschitz with constant $2l-1$ there, so rational mesh interpolation produces both outputs. Set $b_j=\min(b_{j-1}/4,d_j/8)$.

The remaining changes after stage $j$ sum to at most
\[
 \sum_{i>j}2\lambda_i\le\frac{b_j}{8}\sum_{r\ge0}4^{-r}
 =\frac{b_j}{6}.
\]
This is a computable convergence bound. The total change from $g$ is at most $7b_0/6<\tau$. For $j\ge1$ the tail is less than $d_j/4$, so the limit avoids every $\mathcal G_j$.

The limit is a norm since it dominates the sup norm and satisfies the triangle inequality by passage to the limit. The identities $h'(0)=0$ and $2h'(1)=h(1)$ persist. These are precisely the matching conditions for reflection at the axis and for the extension $h(t)=t h(1/t)$ across $t=1$. Thus the limit norm is $C^1$ off zero. The Euclidean coefficient is at least $b_0\prod_{j\ge1}(1-\lambda_j)>0$ since $\sum_j\lambda_j<\infty$. Subtracting this Euclidean term leaves a convex homogeneous function. The Euclidean triangle inequality is strict for nonparallel rays, so the unit ball is strictly convex.
\end{proof}

Taking $g=\|\cdot\|_2$ gives unrealizable strictly convex $C^1$ bodies arbitrarily close to the disk in the profile metric.

\begin{theorem}\label{th:logic}
On program indices promised to give valid normalized $C^1$ names, membership in $\mathcal G_C$ is $\Pi^0_1$-complete for each fixed integer $C\ge4$. Membership in $\bigcup_{C\ge1}\mathcal G_C$ lies in $\Sigma^0_2$ and is $\Pi^0_1$-hard. Both problems are undecidable.
\end{theorem}
\begin{proof}
\textit{Upper bounds.}
For a promise problem, membership in an arithmetical class means agreement on promised indices with a set in that class. Let $D(e,C)$ simulate the search in Lemma~\ref{lem:closed} with program $e$ and halt when it certifies a positive separation. Define $R(e,C,s)$ to mean that $D(e,C)$ has not halted within $s$ steps. This predicate is decidable for all codes by bounded simulation. For each valid input $e$ naming $h_e$,
\[
 \begin{aligned}
 h_e\in\mathcal G_C &\iff \forall s\ R(e,C,s),\\
 h_e\in\bigcup_{C\ge1}\mathcal G_C &\iff
               \exists C\ge1\ \forall s\ R(e,C,s).
 \end{aligned}
\]
The equivalences use compactness of $\mathcal G_C$ and the fact that every nonmember has positive distance from it.

\smallskip\noindent\textit{Hardness.}
We reduce the complement of the halting problem to both tasks. Take the law giving equal probability to weights one and two. Its normalized gauge $g_*=\mu/\mu(e_1)$ belongs to $\mathcal G_4$ since $\mu(e_1)\ge1$ and $M/\mu(e_1)^2\le4$. Lemma~\ref{lem:computation} computes its normalized values at rational directions, including directions outside the octant, and Corollary~\ref{cor:reg} gives a continuous derivative. The $1$-Lipschitz bound gives a computable name for the profile. To compute the derivative uniformly, bracket it at all mesh points by secants, using values on both sides even at the endpoints. Monotonicity of the derivative bounds it on every mesh interval by the outer endpoint brackets. Search for a mesh and precision making all these intervals narrower than the requested error, with slack for rational rounding. Continuity of the derivative on a compact interval guarantees termination.

Given a machine $P$, output the code of the following program. On input $j$, simulate $P$ on empty input through step $j$. If $P$ has not halted, output a $2^{-j-2}$ approximation to the profile of $g_*$ and its derivative. If it first halted at step $s\le j$, run the construction of Theorem~\ref{th:dense} with base $g_*$ and tolerance $2^{-s-3}$ and approximate the resulting profile and derivative to error $2^{-j-2}$. Fix a deterministic search order throughout that construction.

If $P$ never halts, the program names $g_*$. If it halts at $s$, all requests name the same unrealizable perturbation. For any earlier request $j<s$ the error is at most $2^{-j-2}+2^{-s-3}<2^{-j}$. Thus the map on codes is total computable and always produces a valid $C^1$ name. For each $C\ge4$ the output belongs to $\mathcal G_C$, and to the unrestricted range, exactly when $P$ does not halt. This proves both hardness claims under promise-preserving many-one reductions.
\end{proof}

\smallskip\noindent
Corollary~\ref{cor:reg} gives uniqueness of the supporting line at each boundary point for a nonconstant law. This allows flat segments. The strictly convex bodies constructed in Theorem~\ref{th:dense} lie outside the realizable class.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof. The authors revised and formalized it.

\end{document}